\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\title{Repeated nonzero final digits of squares}
\author{Baris Ari\\[2pt]\small Independent Researcher \textperiodcentered{} BarisLabs}
\date{}

\hypersetup{pdftitle={Repeated nonzero final digits of squares},pdfauthor={Baris Ari}}

\begin{document}
\maketitle

\begin{abstract}
For an integer base \(B\ge2\), the lengths of constant nonzero suffixes of
squares are bounded exactly when
\(B\in\{2,4,6,10,12,20,28,42,60\}\), as conjectured by Borade and Mayle.
In every other base, a single nonzero digit occurs as the final digit of
arbitrarily long constant suffixes. The proof uses local square roots and
a coprime integer in \((\sqrt B,\sqrt{2B})\) for each even \(B\ge6400\).
Explicit finite checks cover the smaller even bases.
\end{abstract}

\noindent\textbf{MSC2020.} Primary 11A63. Secondary 11A07.\\
\textbf{Keywords.} Repdigits, square residues, coprime intervals.

\section{The classification}

For \(B\ge2\), write \(R_j=1+B+\cdots+B^{j-1}\). For a digit
\(1\le a<B\) and a length \(j\ge1\), some square ends in \(j\) copies of
\(a\) exactly when \(aR_j\) is a square modulo \(B^j\).
A root of this congruence can be made arbitrarily large by adding
multiples of \(B^j\).

\begin{theorem}\label{thm:classification}
Let \(B\ge2\) and \(E=\{2,4,6,10,12,20,28,42,60\}\).
If \(B\in E\), no square has a constant nonzero suffix of length six or
more. If \(B\notin E\), there is a digit \(1\le a<B\) such that for
every \(j\ge1\) some square ends in \(j\) copies of \(a\).
\end{theorem}

Borade and Mayle conjectured this exceptional set after a search through
base \(100\,000\). They observed that odd bases and multiples of eight
are outside the set \cite[\S6]{BM}. Kiri8128 subsequently gave the same
list, local residue criteria and an interval argument for prime odd part.
Footnote~4 of that account identifies the additional coprimality issue
when the odd part is composite \cite{Kiri}. The interval lemma below
handles all even bases at least \(6400\).

\section{A local criterion}

Put \(D=a(1-B)\). Since \((1-B)R_j=1-B^j\), we have
\[
 (1-B)^2aR_j\equiv D\pmod{B^j}.
\]
Multiplication by the square of the unit \(1-B\) preserves the property
of being a square residue. Thus \(aR_j\) is a square modulo \(B^j\)
if and only if \(D\) is.

\begin{lemma}\label{lem:local}
Suppose that \(D\) is a nonzero square modulo every odd prime dividing
\(B\), and that \(D\equiv1\pmod8\) whenever \(B\) is even.
Then \(D\) is a square modulo every \(B^j\).
\end{lemma}

\begin{proof}
For an odd \(p\mid B\), take a nonzero square root modulo \(p\).
If \(x^2\equiv D\pmod{p^r}\) and \(p\nmid x\), replacing \(x\) by
\(x+c p^r\) changes its square by \(2xc p^r\bmod p^{r+1}\).
Since \(2x\) is invertible modulo \(p\), a suitable \(c\) lifts the
root to \(p^{r+1}\).

At \(2\) the root starts at \(1\bmod 8\). For \(r\ge3\) and an
odd root \(x\bmod 2^r\), the two choices \(x\) and \(x+2^{r-1}\)
give squares differing by \(2^r\bmod 2^{r+1}\).
One of these two odd integers is therefore a root modulo \(2^{r+1}\).
Roots for the smaller exponents follow by
reduction. The Chinese remainder theorem combines the roots at
the prime powers dividing \(B^j\).
\end{proof}

The digit \(a=1\) satisfies Lemma~\ref{lem:local} if \(B\) is odd or
\(8\mid B\). In the remaining even bases, suppose an integer \(b\) obeys
\begin{equation}\label{eq:between}
 \gcd(b,B)=1,\qquad B<b^2<2B.
\end{equation}
Take \(a=b^2-B\). Then \(1\le a<B\), and \(D\equiv b^2\bmod p\)
for each odd \(p\mid B\). Also \(b\) is odd, so
\(D\equiv(1-B)^2\equiv1\bmod 8\). The same digit works at every length.

\section{A coprime integer between the square roots}

\begin{lemma}\label{lem:interval}
For every even \(B\ge6400\) there exists \(b\) satisfying
\eqref{eq:between}.
\end{lemma}

\begin{proof}
Let \(s=\lfloor\sqrt B\rfloor\), and let \(k\) be the number of
distinct prime divisors of \(B\). If \(5d\le2s\), then every integer
in \((s,s+d]\) has square strictly between \(B\) and \(2B\).
Indeed it exceeds \(\sqrt B\) and is at most \(7s/5\).

First take \(k\le8\). Let \(q_i\) be the \(i\)-th prime, with \(q_1=2\).
Among \(n\) consecutive odd integers the \(i\)-th prime factor of \(B\),
for \(i\ge2\), can divide at most \(\lfloor n/q_i\rfloor+1\) of them.
In fact it excludes one residue class of the indices modulo that
prime factor, which is at least \(q_i\).
The following choices give total exclusions less than \(n\).
The last column is a lower bound for \(B\).
\[
\begin{array}{c|r|r|r}
k& n & \sum_{i=2}^k(\lfloor n/q_i\rfloor+1) & B\text{ at least}\\ \hline
1\text{--}5 & 16 & \le15 & 6400\\
6 & 33 & 31 & 30030\\
7 & 64 & 60 & 510510\\
8 & 170 & 167 & 9699690
\end{array}
\]
For the last three rows the bound on \(B\) is the product of the
first \(k\) primes. The last column gives \(B\ge(5n)^2\) in
every row. The \(n\) odd integers in \((s,s+2n]\) therefore
include a coprime candidate within the required square bounds.

Now take \(k\ge9\) and set \(N=(k+1)2^k\). For distinct primes
\(p_1<\cdots<p_k\) dividing \(B\), inclusion--exclusion counts
the integers coprime to \(B\) in any block of \(N\) integers.
For each subset of the primes the count of multiples of its product
differs from \(N\) divided by that product by less than one.
Consequently the coprime count differs from
\(N\prod_{i=1}^k(1-1/p_i)\) by less than \(2^k\).
Since \(p_i\ge i+1\), the product is at least
\(\prod_{i=1}^k i/(i+1)=1/(k+1)\). The coprime count is positive.

To fit this block above \(s\), let \(W_k=5(k+1)2^{k-1}\).
The product of the first nine primes is \(223092870>12800^2=W_9^2\).
As \(k\) increases by one, \(W_k\) grows by a factor at most three,
whereas the prime product grows by a factor at least \(23\).
Induction shows that \(B\ge W_k^2\), so \(s\ge W_k=5N/2\).
The block \((s,s+N]\) gives the desired \(b\).
\end{proof}

\section{Finite checks and completion}

For even \(2\le B<6400\) with \(8\nmid B\), seek \(b\) between
\(\lfloor\sqrt B\rfloor+1\) and \(\lfloor\sqrt{2B-1}\rfloor\),
inclusive. The finite search below finds such a coprime \(b\)
for \(2387\) bases. The bases missed are the nine in \(E\) and the
four in the following table.
\[
\begin{array}{r|r|l}
B&a&(p,\text{ root of }D\bmod p)\\ \hline
54&19&(3,1)\\
66&31&(3,1),\ (11,3)\\
130&79&(5,2),\ (13,1)\\
170&111&(5,1),\ (17,3)
\end{array}
\]
In every row the listed primes are the odd prime divisors of \(B\),
the roots are nonzero, and \(D\equiv1\bmod8\).
Lemma~\ref{lem:local} gives the fixed digit for each of these four
bases.

For \(B\in E\), let \(J_B\) and \(M_B\) be the thresholds and lists of
moduli in the table.
\[
\begin{array}{r|c|l@{\qquad}r|c|l}
 B & J_B & M_B & B & J_B & M_B\\ \hline
 2 & 2 & 4 & 20 & 4 & 128,25\\
 4 & 2 & 8 & 28 & 4 & 128,49\\
 6 & 4 & 16,9 & 42 & 6 & 64,9,49\\
 10 & 4 & 16,5 & 60 & 4 & 128,25,9\\
 12 & 3 & 32,3 & & &
\end{array}
\]

\paragraph{Pseudocode for the finite checks.}
All ranges of integers below include both endpoints.
\begin{enumerate}
\item Start with count zero and an empty set \(U\).
For each even \(B\) from \(2\) through \(6398\) with \(8\nmid B\), test
\(\gcd(b,B)=1\) for integers \(b\) from \(\lfloor\sqrt B\rfloor+1\)
through \(\lfloor\sqrt{2B-1}\rfloor\).
If any test succeeds, increase the count by one. Otherwise insert \(B\)
in \(U\). The outputs are count \(2387\) and
\(U=E\cup\{54,66,130,170\}\).
\item For each row \((B,a)\) of the local-root table compute \(D=a(1-B)\).
Check \(1\le a<B\), \(D\equiv1\pmod8\), and for every listed pair
\((p,x)\) check \(1\le x<p\) and \(x^2\equiv D\pmod p\).
Check that removing all powers of two and of the listed primes
reduces \(B\) to one.
\item For each \(B\in E\) and each \(m\in M_B\), check \(m\mid B^{J_B}\).
Form the set \(S_m\) by inserting the remainder of \(x^2\) modulo \(m\)
for each integer \(x\) from \(0\) through \(m-1\).
For each digit \(a\) from \(1\) through \(B-1\), check that the remainder
of \(a(1-B)\) is outside \(S_m\) for at least one \(m\in M_B\).
All these checks succeed.
\end{enumerate}

For \(B\in E\) and \(j\ge J_B\), a square root of \(D\) modulo \(B^j\)
would reduce to a root modulo every \(m\in M_B\), contrary to the last
check. Since every \(J_B\le6\), this completes the proof of
Theorem~\ref{thm:classification}.

\section*{Formalisation and provenance}

The research note, verifier and original Lean proof appeared in the
BarisLabs \href{https://github.com/barislabs/math-research/tree/baf988ee446bda3976db90fda906f223d03beacf/nine-bases}{v1.0.0 source release}
\cite{Release}. The release note uses Kanold's estimate for Jacobsthal's
function as stated by McMullen \cite[Theorem 9.2]{McMullen}.
This article expands the note and replaces that step with the elementary
counting argument of Lemma~\ref{lem:interval}, as in the Lean proof.

\texttt{Repdigits.classification} is registered in Palomar
\cite{Palomar}. It states that eventual absence of nonzero repdigit
square residues is equivalent to membership in \(E\).
The \href{https://github.com/barislabs/math-research/tree/76f1c389aa4ac4523da46a2abad8719d278e83d5/nine-bases}{registered source}
pins Lean 4.36.0 and Mathlib. Its finite certificates are evaluated in
Lean's kernel. The finite checks in the written argument can also be
reproduced with the original
\href{https://github.com/barislabs/math-research/blob/baf988ee446bda3976db90fda906f223d03beacf/nine-bases/verify.py}{Apache 2.0 verification script}.
Lean Doctor was used locally to inspect a saved build log.

\paragraph{Contributions and AI assistance.}
Baris Ari set the research goals, directed the work through BarisLabs and
approved release. OpenAI Codex agents searched the literature, developed
the mathematical arguments, wrote the Lean formalisation and checking
programs, and prepared the research note and this article. Separate
agents reviewed the arguments, formal statements and computations.
The original release records Baris Ari's review of that earlier result.
The formal verification and review by agents are documented in the
release and registry records.

\paragraph{Licence.}
This article is distributed under the
\href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons
Attribution 4.0 International licence}.

\end{document}